\documentclass[10pt,a4paper,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\prf}[1]{\phantomsection\label{pr:#1}}
\newcommand{\linkpf}[1]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[pr:#1]{p.~\pageref*{pr:#1}}}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\title[Matrix entropy and Gibbs sampling]{Sharp matrix entropy inequalities for overlapping observations and Gibbs sampling}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp matrix entropy inequalities for overlapping observations and Gibbs sampling}}
\begin{document}
\begin{abstract}
We determine the sharp uniform marginal trace entropy region for arbitrary overlapping blocks of a Gibbs field with a positive definite matrix of interaction bounds. Each site can be vector valued. The same region governs products in the trace-exponential form with noncommuting factors. For an independent choice among sequences of block updates, one matrix gives the optimal complete entropy contraction, with the sequence disclosed or hidden, and the optimal modified logarithmic Sobolev rate of the associated jump. At every positive time the sharp entropy contraction is the norm of a solution of a linear matrix equation. Under a cost constraint a single vector certifies the best jump rate. On $n$ sites at most $n$ sequences suffice, and we give the unique optimal intensities for single-site updates. A Gaussian member attains all the constants as suprema. The proof uses random Lipschitz representations of observations in the two directions and diffusion of each matrix factor at a separately chosen speed in each coordinate.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\noindent\begingroup\small\setlength{\tabcolsep}{4pt}%
\begin{tabularx}{\linewidth}{@{}p{.27\linewidth}Xl@{}}\toprule
Hypotheses & Conclusion & Result, proof\\\midrule
Overlapping subsets & All marginal entropy weights and all trace-exponential weights, uniformly in matrix size. & \linkpf{blocks}\\
General observations & Forward and posterior Lipschitz matrices give one spectral test. & \linkpf{channels}\\
Conditional draws & A comparison by a scalar Gaussian field on the same graph. & \linkpf{couple}\\
Random sequences of updates & Sharp contraction and continuous-time entropy production. & \linkpf{words}\\
Continuous time & The sharp profile and its asymptotic exponent for any law on finite sequences. & \linkpf{time}\\
Update costs & A dual formula for the best rate and a sharp bound on the number of sequences. & \linkpf{budget}\\
Nonconvex site potentials & An alternative bound by one-dimensional transport, including double wells. & \linkpf{quant}\\
\bottomrule
\end{tabularx}\endgroup
\par\medskip

\section{Observing several blocks}
Write $X=(X_1,\ldots,X_n)$, with $X_i$ in a Euclidean space of positive finite dimension. First take a positive density proportional to $e^{-V}$ on a product of compact rectangles with nonempty interiors. Suppose $V$ is $C^2$ up to the boundary and
\begin{equation}\label{curv}
  V''_{ii}\succeq a_i I,\qquad
  \|V''_{ij}\|_{\rm op}\le J_{ij}\quad(i\ne j),\qquad
  Q=\operatorname{diag}(a_i)-J\succ0
\end{equation}
for a symmetric entrywise nonnegative $J$ with zero diagonal. This includes signed and nonlinear interactions on any graph. We allow unrestricted Euclidean space by exhaustion. Separate log-concave factors at sites, including restrictions to convex sets of positive measure, are allowed by approximation. Write $\Sigma=Q^{-1}$. It has nonnegative entries by a Neumann series after diagonal scaling.

For a positive semidefinite matrix function $F$ put
\[
 H(F)=\E\Tr F\log F-\Tr M\log M,\quad M=\E F,\qquad 0\log0=0.
\]
All sizes are finite and arbitrary. We use finite means and finite entropy. For any finite list of nonempty blocks $B$ let $P_B$ restrict scalar coordinate vectors to $B$, and set
\[
 E_B=\Sigma P_B^\top(P_B\Sigma P_B^\top)^{-1},\qquad L_B=E_B P_B .
\]
These are the conditional mean extension and the mean update keeping $B$ for the scalar Gaussian with precision $Q$. On $B$ the extension is the identity and on $D=B^c$ it is $Q_{DD}^{-1}J_{DB}$, by the block equations. We set $L_\varnothing=0$. Write $\rho$ for spectral radius.

\begin{theorem}\label{blocks}
For nonnegative weights $c_B$ the following are equivalent uniformly over the laws above.
\begin{enumerate}[label=(\roman*)]
\item $\rho(\sum_B c_B L_B)\le1$.
\item $\sum_B c_B H(\E[F\mid X_B])\le H(F)$ for all $F$.
\item For positive definite matrix functions $A_B$ of $X_B$ with bounded logarithms and arbitrary Hermitian $K$,
\begin{equation}\label{tr}
 \E\Tr\exp\Big(K+\sum_B c_B\log A_B\Big)
 \le\Tr\exp\Big(K+\sum_B c_B\log \E A_B\Big).
\end{equation}
\end{enumerate}
Necessity already follows for scalar tests. For singletons with $c_i=1/p_i>0$ the condition is $\Sigma\preceq\operatorname{diag}(p_i\Sigma_{ii})$.
\end{theorem}

Here the uniform class fixes $Q$. In prescribed site dimensions use the first coordinate at each site for the scalar Gaussian and independent Gaussian residuals of curvatures $a_i$. The example with no truncation can also be approached on boxes. Conjugating $L_B$ by $\Sigma^{-1/2}$ on the left and $\Sigma^{1/2}$ on the right gives an orthogonal projection. This proves the singleton formula by diagonal scaling. Equivalently, for any family of blocks the test is the usual Gaussian projection inequality. The main assertion is its sufficiency for the entire interacting class and arbitrary quantum side information.

For scalar Gaussian vectors the underlying comparison is the Gaussian Brascamp--Lieb inequality \cite{cdp}. Semigroup proofs of product inequalities are developed in \cite{bclm}. The comparison matrix in \eqref{curv} occurs in covariance estimates of Menz \cite{menz}. Caputo and Salez \cite{cs} treat scalar entropy factorization by curvature, including Gaussian free fields, and Ascolani, Lavenant and Zanella \cite{alz} study relative entropy contraction for log-concave Gibbs sampling. We use the trace duality of \cite{bsw,erc} and Lieb's concavity theorem \cite{lieb}. The issue here is to keep the Gaussian projection constant through all cross terms of a matrix product, including when the same site occurs in several different observations.

\section{A comparison for channels}
Let $X$ and each $Y_a$ take values in products of compact rectangles with positive smooth marginal densities (one continuous derivative suffices). Each pair $(X,Y_a)$ has its own joint law with the common input marginal. Write
\[
 T_a u=\E[u(Y_a)\mid X],\qquad T_a^*F=\E[F(X)\mid Y_a].
\]
Suppose each conditional draw is given by a random map with randomness independent of its argument. For the forward map require, almost surely,
\[
 |Y_{aj}(x)-Y_{aj}(x')|\le\sum_i R_{a,ji}|x_i-x_i'|.
\]
For the reverse map use $S_a$ in the same way with the roles exchanged. All bounds are nonnegative scalar matrices. Neither a common coupling across observations nor a joint inverse is required.
\begin{theorem}\label{channels}
If $\rho(\sum_a c_a S_a R_a)\le1$, then
\begin{equation}\label{ent}
             \sum_a c_a H(T_a^* F)\le H(F).
\end{equation}
Equivalently, \eqref{tr} holds with $T_a\log A_a$ in the exponent on the left and output expectations on the right.
\end{theorem}

\subsection{Choosing the speeds}
Discard zero weights. Index a nonnegative matrix $D$ by output coordinates $u=(a,j)$, $v=(b,k)$, where a coordinate may itself be a vector. Set
\begin{equation}\label{inc}
                  D_{uv}=c_b(R_b S_a)_{kj}.
\end{equation}
Its nonzero spectrum is that of $\sum_a c_a S_a R_a$, by interchanging the factors of a rectangular product and transposing. Under strict slack choose positive vectors $r,l$ with $Dr\le r$, $D^\top l\le l$, for example by applying the corresponding resolvents at one to the all-ones vector. With $d_u=l_u/r_u$ one has
\begin{equation}\label{schur}
             \sum_{uv} d_u D_{uv} z_u z_v\le \sum_u d_u z_u^2 .
\end{equation}
Use $2z_uz_v\le z_u^2 r_v/r_u+z_v^2 r_u/r_v$ and sum. We diffuse coordinate $u=(a,j)$ at speed $d_u/c_a$. The distinction between two copies of a site is necessary for this choice.

For instance, for two overlapping blocks the return from one observed coordinate to a coordinate in the other runs through every input coordinate $i$. The sum $\sum_i R_{b,ki}S_{a,ij}$ counts all of them, including coordinates in the intersection. A separate speed for each copy permits the same quadratic form \eqref{schur} to control the cross terms.

\subsection{The trace calculation}
For Hermitian $H$ write $\langle U,V\rangle_H=\Tr U\,\mathrm D\exp_H[V]$. This real inner product follows by diagonalization, with the positive divided differences of the exponential as weights. For vectors of matrices sum over the Euclidean coordinates. Lieb's concavity of $A\mapsto\Tr\exp(K+\log A)$ gives, for each $A\succ0$ and Hermitian $Z$,
\begin{equation}\label{lieb}
 -\Tr e^H\,\mathrm D^2\log_A[Z,Z]\ \ge\
                 \|\mathrm D\log_A[Z]\|_H^2 .
\end{equation}
Indeed differentiate twice at $A$ with $K=H-\log A$ held fixed. Thus $H$ can involve every other observation.

\begin{proof}[Proof of Theorem~\ref{channels}]\prf{channels}
First assume strict slack. Evolve each $A_a$ by its own marginal reversible diffusion, entry by entry. With $p_a$ the density of $Y_a$ its Neumann generator is
\[
 \mathcal L_a f=p_a^{-1}\sum_j (d_{aj}/c_a)\operatorname{div}_j(p_a\nabla_j f).
\]
Here $d_{aj}=d_{(a,j)}$. This semigroup preserves the mean and a common positive spectral interval. Write $U_a=\log A_a$, $H=K+\sum_a c_a T_a U_a$ in this proof, and
\[
 z_{aj}^2=\E\big\|\nabla_j U_a(Y_a)\big\|_{H(X)}^2
\]
under the indicated pair. We show that $\E\Tr e^H$ increases. Differentiating gives for each output the pairing of $T_a^*e^H$ with $c_a\mathrm D\log_{A_a}[\mathcal L_a A_a]$. Integrate by parts, using self-adjointness of the differential of the logarithm. For each coordinate $u=(a,j)$ the contribution is
\[
 d_u\left\{-\E\Tr (T_a^*e^H)\,\mathrm D^2\log_{A_a}[\nabla_j A_a,\nabla_j A_a]
       -\E\Tr \nabla_j(T_a^*e^H)\cdot\nabla_j U_a\right\},
\]
where repeated Euclidean components are summed. By \eqref{lieb} the first signed term in braces is at least $z_u^2$ after lifting to the pair.

For the second term differentiate the reverse map at $Y_a$ and then the exponential at the resulting $X$. The norm of its pairing with $\nabla_j U_a$ is bounded in expectation by
\[
 z_{aj}\sum_i S_{a,ij}\big(\E\|\nabla_i H(X)\|_{H(X)}^2\big)^{1/2}.
\]
Indeed the transpose derivative acts only on the Euclidean index, with operator norm bounded by $S_{a,ij}$. Use Cauchy--Schwarz in the indicated inner product and then in probability. Differentiating the forward maps and using conditional Jensen at fixed $X$ gives
\[
 \big(\E\|\nabla_i H(X)\|_{H(X)}^2\big)^{1/2}
 \le\sum_{b,k} c_b R_{b,ki}z_{bk}.
\]
These two estimates give $z_u(Dz)_u$. Now \eqref{schur} proves monotonicity.

Here are details for weak derivatives. The closed Neumann form on $W^{1,2}$ gives the stated Markov semigroup by the spectral theorem and scalar truncation of the form. The null space consists of constants by connectedness. For positive time the entries lie in the generator domain and are differentiable in $L^2$. The chain rule in the pairing follows from bounded derivatives on a common spectral interval, with quadratic remainder in $L^1$. For smooth functions the random map differentiation is Rademacher's theorem and Fubini. The derivative bounds extend composition to $W^{1,2}$ by smooth approximation. The pushforward averaged over the randomness is the specified marginal, so the errors of the values and of the composed gradients go to zero in $L^2$. The same argument permits the bounded Sobolev test $\mathrm D\log_{A_a}[T_a^*e^H]$ in the form identity. The norms at $H$ are uniformly equivalent to Hilbert--Schmidt norms for the fixed bounded tests. No such equivalence factor enters \eqref{schur}. Convergence to the means as time goes to infinity and continuity at zero give the trace inequality. Scale the weights up to the boundary by a limit from below.

For duality normalize $\Tr M=1$, $M=\E F$, and put $F_a=T_a^* F$. Under \eqref{ent}, joint convexity of relative entropy gives
\[
 \E\Tr F_a(\log A_a-\log F_a)
       \le \Tr M(\log\E A_a-\log M).
\]
In the variational formula for the log trace integral, the objective
$\E\Tr F(H-\log F)$ is thus at most $\Tr M(K+\sum_a c_a\log\E A_a-\log M)$. Optimize to obtain the trace comparison. Conversely use $A_a=F_a$ and $K=(1-\sum_a c_a)\log M$. The right side is one and the same variational formula gives \eqref{ent}. Start on a bounded positive spectral interval, then clip eigenvalues above and add a vanishing positive scalar. Input entropy converges by integration and output entropy is lower semicontinuous by conditional $L^1$ convergence. This includes singular means.
\end{proof}

\section{Conditional draws}
A one-site hypothesis suffices. Suppose that for fixed values of the other sites, a conditional draw at $i$ can be made by a common random map satisfying
\begin{equation}\label{local}
 |X_i(x)-X_i(x')|\le a_i^{-1}\sum_{j\ne i}J_{ij}|x_j-x'_j|.
\end{equation}
This map retains the conditional distribution at every boundary value.

\begin{lemma}\label{couple}
Condition \eqref{curv} implies \eqref{local}. Under \eqref{local} and $Q\succ0$, a conditional draw of the full configuration given $X_B$ has random map bound $E_B$.
\end{lemma}
\begin{proof}\prf{couple}
For the first assertion run the one-site Langevin diffusion with drift $-\nabla_i V$, noise $\sqrt2$ times Brownian motion and normal reflection on its rectangle, with the same noise and initial point for every boundary. The reflected solution can be obtained by the coordinate Skorokhod map on intervals and Picard iteration for the Lipschitz drift. Its Neumann generator is in divergence form, so the conditional law is stationary. In the differential of squared distance between two solutions the reflection terms are nonpositive by convexity of the box. Thus the upper distance derivative, in the integrated sense, is at most
$-a_i$ times distance plus $\sum_{j\ne i}J_{ij}|x_j-x'_j|$, by integration of the Hessian along segments. One can first differentiate the square root of squared distance plus $\delta$ and let $\delta\downarrow0$. At equal boundary data this proves convergence by coupling to stationarity. At different data it gives \eqref{local} at every finite time. Take a subsequential weak limit of the laws of the random maps in the compact space of maps with this bound, using a countable dense set of arguments and continuous extension.

For the second assertion fix $B$ and sweep through $D=B^c$ repeatedly using fresh one-site maps. Start at constants on $D$. If boundary distances are bounded by $v\ge0$, then throughout the sweeps the distances on $D$ are at most $u=Q_{DD}^{-1}J_{DB}v$. Indeed each update preserves the bounds by its defining row equation. For identical boundaries, use the positive vector $Q_{DD}^{-1}{\bf1}$ to weight the supremum distance. Each full sweep contracts it strictly by the maximum of the ratios of the off-diagonal weighted sums to the diagonal terms. The conditional law is invariant, so convergence and the same compactness argument give the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{blocks}]\prf{blocks}
Use $R_B=P_B$, $S_B=E_B$ in Theorem~\ref{channels}. For the Gaussian member use scalar perturbations of one by a centred linear function, first truncated and centred again. Conditional means of linear functions are the corresponding orthogonal projections in Gaussian $L^2$. Their weighted sum has the spectrum in (i), proving necessity by second variation.

To remove the box, exhaust by increasing rectangles. Separate convex penalties can first be approximated by maxima of finitely many affine minorants, then smoothed, keeping a fixed affine lower bound up to a constant. The Hessian bounds persist. Positive definiteness gives Gaussian domination up to a linear exponential. Total variation convergence of the joint laws gives convergence of conditional expectations of bounded tests in integrated norm. Insert the approximating conditional with the limiting marginal, bounding the error by the joint and marginal errors. This argument also gives convergence for any fixed finite composition of Gibbs updates by telescoping, since the limiting law is stationary. Approximate general tests as in Theorem~\ref{channels}.
\end{proof}

\section{Sequences of updates}
A word $w=(B_1,\ldots,B_m)$ specifies the sets to keep in successive block draws. The empty word means identity. Choose the word independently with probabilities $\alpha_w$. Define
\[
 R_w=L_{B_m}\cdots L_{B_1},\qquad
 S_w=L_{B_1}\cdots L_{B_m},\qquad
 \kappa=\rho\bigg(\sum_w\alpha_w S_wR_w\bigg).
\]
Write $F_w$ for the posterior mean of the input test given the final configuration for that word, and $AF=\sum_w\alpha_w F_w$ for the density update when the word is hidden. For the rate-one jump with this update use the entropy production convention
\[
 \mathcal D(F)=H(F)-H(AF)+\E D(AF\Vert F),\quad
 D(U\Vert V)=\Tr[U(\log U-\log V)-U+V],
\]
with infinite value for failure of support. This equals $\E\Tr(F-AF)\log F$ on a bounded positive spectral interval. Reversibility of a whole word is unnecessary.
\begin{theorem}\label{words}
Uniformly over \eqref{curv}, in every matrix size,
\begin{align*}
 \sup \frac{H(AF)}{H(F)}
   =\sup\frac{\sum_w\alpha_w H(F_w)}{H(F)}&=\kappa,\\
 \inf \frac{\mathcal D(F)}{H(F)}&=1-\kappa .
\end{align*}
The extrema here denote sharp constants over the class and tests of finite positive entropy. Countable distributions on finite words are allowed. The upper contraction bounds and lower rate bound also hold under \eqref{local} alone for smooth positive box densities.
\end{theorem}
\begin{proof}\prf{words}
Stationarity and reversibility of each step give the reverse word for the posterior draw. Compose the maps of Lemma~\ref{couple}. Apply Theorem~\ref{channels} with weights $\alpha_w/(\kappa+\epsilon)$. The matrices $L_B$ are orthogonal projections in the $Q$ metric, so each $S_wR_w$ is positive semidefinite in that metric. Thus partial sums suffice for the countable case, and $0\le\kappa\le1$. Let $\epsilon$ decrease to zero and use convexity and nonnegativity of relative entropy.

For sharpness let $\gamma_v$ denote the Gaussian of mean $v$ and covariance $\Sigma$. Choose $\|v\|_Q=1$ maximizing $\sum\alpha_w\|R_w v\|_Q^2=\kappa$. Each word sends $\gamma_{tv}$ to $\gamma_{t R_w v}$ by the conditional Gaussian formula and stationarity. Fix a finite nonempty set $I$ of words, $0<\delta<1/2$, and let $f$ be the density relative to $\gamma_0$ of
\[
 (1-2\delta)\gamma_{tv}+\delta\gamma_0+
               \frac{\delta}{|I|}\sum_{w\in I}\gamma_{tR_w v}.
\]
Then $H(f)\le t^2/2$ by convexity and the projection bounds. Each principal returned component with $w\in I$ integrates $\log f$ to at least $\log(\delta/|I|)+t^2\|R_wv\|_Q^2/2$, by using its matching term. Everywhere $\log f\ge\log\delta$. Hence
\[
 \E(Af)\log f\ \ge\
 \log(\delta/|I|)+(1-2\delta)\frac{t^2}2
                     \sum_{w\in I}\alpha_w\|R_wv\|_Q^2 .
\]
This quantity is $H(f)-\mathcal D(f)$ and is at most $H(Af)$. First let $t\to\infty$, then $\delta\downarrow0$ and exhaust the words. The same lower estimate divided by $H(f)\to\infty$ covers $\kappa=0$ (use the Gaussian mean to bound entropy below). Multiplication by the identity works in each size.
\end{proof}

In particular for a single random block update the constant is $\rho(\sum_B\alpha_B L_B)$. If one site $i$ is refreshed with probability $\alpha_i$, the sharp rate is
\[
 \lambda_{\min}\big(Q^{1/2}\operatorname{diag}(\alpha_i/a_i)Q^{1/2}\big),
\]
since $I-L_{\{i\}^c}=e_i e_i^\top Q/a_i$. The disclosed and hidden constants coincide here as suprema over tests even though the two second variations can differ.

\section{Contraction at every time}
Let updates occur at the times of a rate-one Poisson process, choosing an independent word with the given probabilities at each update. Write $A_t=\exp(t(A-I))$ for the density evolution. In Euclidean coordinates put
\[
 C_w=Q^{1/2}R_wQ^{-1/2},\qquad
 \mathcal T(M)=\sum_w\alpha_w C_w^\top M C_w
\]
on real symmetric $n$ by $n$ matrices. The norm below is the operator norm.

\begin{theorem}\label{time}
At each $t\ge0$ the sharp coefficient $\sup H(A_tF)/H(F)$ over the class in \eqref{curv} is $\|M(t)\|$, where
\[
 M'(t)=\mathcal T(M(t))-M(t),\qquad M(0)=I .
\]
It is unchanged by disclosing all update words and times. The initial rate and the asymptotic exponential rate are respectively
\[
 -\left.\frac{\dd}{\dd t}\right|_{0+}\log\|M(t)\|=1-\kappa,
 \qquad
 \lim_{t\to\infty}-t^{-1}\log\|M(t)\|=1-\rho(\mathcal T).
\]
\end{theorem}
\begin{proof}\prf{time}
Conditionally on $j$ jumps the concatenated word has mean squared norm matrix $\mathcal T^j(I)$ by successive conditioning. The waiting times convey no further information about the configuration given this sequence. Apply Theorem~\ref{words} to the Poisson mixture of the concatenations. It gives
$M(t)=e^{-t}\sum_{j\ge0}t^j\mathcal T^j(I)/j!$ and the claimed coefficient. At zero the expansion starts with $I+t(\mathcal T(I)-I)$, giving the initial rate.

For a positive linear map $\mathcal U$ on the symmetric matrices, its induced norm is $\|\mathcal U(I)\|$ by applying it to $-I\preceq X\preceq I$. In particular $\|M(t)\|=\|\exp(t(\mathcal T-I))\|$. The spectral radius of $\mathcal T$ is a nonnegative eigenvalue. To see this, perturb the map by $\epsilon\Tr(X)I$ and normalize its action on positive matrices of trace one. A fixed point exists by Brouwer and is positive definite. Its eigenvalue is the spectral radius since the order interval between this eigenvector and its negative is the unit ball of a norm. Let $\epsilon$ tend to zero and use continuity. The Jordan form of the exponential now proves the limit.
\end{proof}

The following criterion tells when the initial exponent persists. Write
$E=\ker(\kappa I-\mathcal T(I))$.

\begin{corollary}\label{unchanged}
Equality $\|M(t)\|=\exp(-(1-\kappa)t)$ at one positive time is equivalent to equality at every time and to $\rho(\mathcal T)=\kappa$. It holds precisely when $E$ contains a nonzero subspace invariant under every $C_w$ with $\alpha_w>0$.
\end{corollary}
\begin{proof}\prf{unchanged}
Every $\mathcal T^j(I)$ is bounded above by $\kappa^j I$. Equality in the exponential bound at a positive time forces a unit vector $v$ of equality for all these bounds, since every Poisson coefficient is positive. This gives equality at all times. Conversely $\rho(\mathcal T)=\kappa$ gives the lower bound by the spectral radius of the exponential, and equality for all times implies this identity by Theorem~\ref{time}.

Put $D=\kappa I-\mathcal T(I)$. The identities on $v$ give $v^\top\mathcal T^j(D)v=0$ for every $j\ge0$. Each such expression is an average of nonnegative quadratic forms of $D$ on products of length $j$ applied to $v$. Thus all these images belong to $E$, and their span is invariant. Conversely for a unit vector in such a subspace the same identities give $v^\top\mathcal T^{j+1}(I)v=\kappa v^\top\mathcal T^j(I)v$ for every $j$.
\end{proof}

For example let $Q$ have diagonal entries one and off-diagonal entries $-r$, $0<r<1$, in dimension two. Take a single word keeping site one, then site two. In the transformed coordinates the two projections have unit vectors $u,v$ proportional to $Q^{-1/2}e_1,Q^{-1/2}e_2$ with $u^\top v=r$. Thus $C_w=rvu^\top$ and $C_w^j=r^{2j-1}vu^\top$ for $j\ge1$. Consequently
\[
 \|M(t)\|=e^{-t}\{1+(e^{tr^4}-1)/r^2\}.
\]
The initial rate $1-r^2$ is strictly smaller than the limiting rate $1-r^4$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[->] (-.25,0)--(4.25,0) node[right] {$u$};
\draw[->] (0,-.15)--(3.05,3.05) node[above] {$v$};
\draw[very thick,Blue,->] (0,0)--(3.6,0);
\draw[very thick,Rust,->] (3.6,0)--(1.8,1.8);
\draw[thick,Teal,->] (1.8,1.8)--(1.8,0);
\draw[thick,Rust,->] (1.8,0)--(.9,.9);
\node[below] at (1.8,0){$r^2 u$};
\node[left] at (1.75,1.9){$r v$};
\node[left] at (.8,1){$r^3 v$};
\begin{scope}[shift={(5.8,0)},x=1.12cm,y=3cm]
\draw[->] (0,0)--(5.3,0) node[right] {$t$};
\draw[->] (0,0)--(0,1.14) node[above] {coefficient};
\foreach \a in {1,2,3,4,5}{\draw (\a,.015)--(\a,-.015) node[below] {$\a$};}
\node[left] at (0,1){$1$};
\draw[Rust,thick,dashed,domain=0:5,samples=65] plot (\x,{exp(-.5*\x)});
\draw[Blue,very thick,domain=0:5,samples=65] plot (\x,{2*exp(-.75*\x)-exp(-\x)});
\node[Rust] at (3,.63){$e^{-t/2}$};
\node[Blue,anchor=west] at (2.23,.9){$\|M(t)\|$};
\draw[Blue,->] (2.55,.8)--(1.45,.46);
\end{scope}
\end{tikzpicture}
\caption{A two-site sweep with $r=1/\sqrt2$. Projecting along the two lines gives the successive powers on the left. On the right the sharp coefficient $2e^{-3t/4}-e^{-t}$ falls below the bound from the initial rate.}
\end{figure}

\section{Choosing updates under a cost constraint}
Levine and Casella \cite{lc} studied how to select the probabilities of a random scan. Chimisov, {\L}atuszy\'nski and Roberts \cite{clr} optimize a spectral gap computed from a Gaussian approximation. Here we can optimize the uniform entropy production from Theorem~\ref{words} even when an update is an ordered sequence of draws.

Fix a finite nonempty set of words. A jump of type $w$ costs $d_w>0$ and has Poisson intensity $\lambda_w\ge0$. Impose $\sum_w d_w\lambda_w=1$. With $D_w=S_wR_w$ the sharp uniform rate over \eqref{curv} is
\[
 r(\lambda)=\min_{\|v\|_Q=1}\sum_w\lambda_w(1-\|R_wv\|_Q^2).
\]
Indeed one normalizes the intensities to probabilities and multiplies the rate by their sum.

\begin{theorem}\label{budget}
The optimal rate satisfies
\begin{equation}\label{dualrate}
 r_*=\max_\lambda r(\lambda)=
 \min_{\substack{v\ge0\\\|v\|_Q=1}}\ \max_w
                 \frac{1-\|R_wv\|_Q^2}{d_w}.
\end{equation}
Some optimum uses at most $n$ words. This bound is sharp.

If the choices are the $n$ individual site refreshes, put $z_i=\sqrt{a_i d_i}$ and $G=z^\top\Sigma z$. Then the unique optimum and the rate are
\[
 \lambda_i=\frac{a_i(\Sigma z)_i}{G z_i},\qquad r_*=\frac1G.
\]
\end{theorem}
\begin{proof}\prf{budget}
The left side of \eqref{dualrate} is at most the right side by testing on any of the indicated vectors. The reverse inequality uses the entrywise positivity of a perturbation. Write $p_w=d_w\lambda_w$ and take $b=\max_w d_w^{-1}$. The matrices
\[
 B_w=bI-(I-D_w)/d_w,\qquad B(p)=\sum_w p_w B_w
\]
are entrywise nonnegative and self-adjoint in the $Q$ inner product. Minimizing the largest eigenvalue of $B(p)$ over the probability simplex gives $b-r_*$. For $\epsilon>0$ minimize instead the largest eigenvalue of
$B(p)+\epsilon u u^\top Q$, where $u=\Sigma{\bf1}>0$. Since $u^\top Q={\bf1}^\top$, the perturbed matrix is strictly positive. At a minimizer $p$ its Perron eigenvalue is simple, with positive eigenvector $v$ of $Q$ norm one.

Differentiate the eigenvalue on the segment from $p$ to each vertex. Pairing the differentiated eigenvector equation with $v$ gives
\[
 \langle v,B_wv\rangle_Q\ge\langle v,B(p)v\rangle_Q .
\]
Equality holds on the support by averaging. The corresponding vectors $B_wv$ therefore lie in one affine hyperplane. By Carath\'eodory's theorem at most $n$ of them suffice to represent $B(p)v$. The new mixture keeps the same positive eigenvector and hence the same perturbed maximum eigenvalue. Along a sequence $\epsilon\downarrow0$ take limits of these mixtures and vectors. The perturbation tends uniformly to zero in norm. The limiting mixture is optimal, still supported on at most $n$ words, and the limiting nonnegative vector gives $\langle v,B_wv\rangle_Q\ge b-r_*$ for every $w$. This proves \eqref{dualrate}.

For single sites the rate bound $r(\lambda)\ge r$ is equivalent to
$\operatorname{diag}(\lambda_i/a_i)\succeq r\Sigma$ by congruence. Testing at $z$ gives $rG\le1$. Equality forces the difference to kill $z$, hence forces the displayed intensities. They are positive and obey the budget. At $r=1/G$ the quadratic form of the difference at $x$ is
\[
 \frac1{2G}\sum_{i,j}\Sigma_{ij}z_i z_j
                  (x_i/z_i-x_j/z_j)^2\ge0 .
\]
This also proves sharpness of the support bound.
\end{proof}

\begin{corollary}\label{period}
Fix a finite nonempty alphabet of block draws. Let $\kappa_k^*$ be the smallest uniform entropy coefficient over distributions on words of length $k$, and let $a(k)=\min_{|w|=k}\|R_w\|_Q^2$, using the induced operator norm. Then
\[
 \frac{a(k)}n\le\kappa_k^*\le a(k),\qquad
 \lim_{k\to\infty}(\kappa_k^*)^{1/k}=
 \lim_{k\to\infty}a(k)^{1/k}=\inf_{|w|\ge1}\rho(R_w)^{2/|w|}.
\]
\end{corollary}
\begin{proof}\prf{period}
The trace of each $C_w^\top C_w$ is at least $a(k)$, so the largest eigenvalue of the average is at least $a(k)/n$. A deterministic choice gives the upper bound. Submultiplicativity gives the limit of $a(k)^{1/k}$ as its infimum. Repetition of any fixed word and the spectral radius formula bound this limit above by $\rho(R_w)^{2/|w|}$. The reverse bound on the infima follows from $\rho(R_w)\le\|R_w\|_Q$.
\end{proof}

\section{A transport bound for double wells}
For a smooth strictly positive one-dimensional probability density $p$ with mean $m$, let
\[
 \tau_p(x)=\frac{\int_x^\infty (y-m)p(y)\dd y}{p(x)}
\]
on its open support. For an even $C^2$ potential $V_i$ on the line with $V_i^{\prime\prime}$ nondecreasing on $[0,\infty)$, as in \cite{spins}, put $t_i=\sup_{h,x}\tau_{p_h}(x)$ with $p_h\propto e^{-V_i(x)+hx}$. These constants concern individual sites before coupling.
\begin{proposition}\label{quant}
Suppose $V_i''$ is bounded below by a positive number outside a bounded interval. Then $t_i<\infty$. For bilinear couplings $|B_{ij}|\le J_{ij}$ and any log-concave site factors, \eqref{local} holds with $a_i=1/t_i$. Consequently all upper bounds above apply when $\operatorname{diag}(1/t_i)-J\succ0$.
\end{proposition}
\begin{proof}\prf{quant}
Differentiating an interior quantile with respect to its linear field gives $\tau_p$ at that quantile. At a point $x$ of the modified law choose a bare tilt having the same distribution function at $x$, possible by continuity and the limits in the field. The ratio of the modified density to this tilt is log-concave. Its superlevel interval at one contains $x$ since the two sides each have equal masses under both laws. The densities therefore compare at $x$, and within each side the modified law has smaller mean distance to $x$, by one crossing. The numerator in $\tau$ is the product of the two side probabilities times the difference of the conditional means. Hence the modified velocity is no larger than the bare one at $x$.

Write $V_i$ as a uniformly convex potential plus a bounded function. Correct its curvature on a compact interval and compensate the integral of the correction symmetrically with a smaller decrease on two sufficiently long outer intervals. The correction has zero integral and first moment and hence a bounded double primitive. For curvature at least $a>0$, the identity
\[
 p(x)=\int_{u<x<v}\big(V_i'(v)-V_i'(u)\big)p_h(u)p_h(v)\dd u\dd v
\]
with $p=p_h$ follows by parts, and bounds $\tau$ by $1/a$. A bounded perturbation changes the two-density numerator and the one-density denominator by bounded factors uniformly in the tilt. The quantile coupling proves the assertion on rectangles and the preceding exhaustion applies.
\end{proof}

Double wells can violate the matrix test even for an integrable law.
For a fixed quartic field it remains open whether matrix tests allow the zero-field conditional operators of the scalar comparison \cite{spins}.

Bochi and Morris \cite{bm} give counterexamples to finiteness for the lower spectral radius. Our factors are nonnegative projections in the same metric.
\begin{question}
If $n\ge3$, $J_{ij}>0$ for $i\ne j$ and the alphabet consists of the $n$ single-site refreshes, does some finite word attain the infimum in Corollary~\ref{period}?
\end{question}

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}